\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\title{Matching source sectors and finite spectral ambiguity\protect\\ for fixed commuting reflected operators}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For two fixed commuting local Hermitian sources in a finite Gaussian site-pair model, exact vector reflection makes the spectral record of pure hidden extensions a linear image of the simplex of matching irreducible source sectors. A single matching type fixes all records; for known sources, exact recovery is a row-span condition. We construct an exact two-sector alias for every predetermined finite centre and target-boost menu even with complete signed directions and entire other-centre reflected curves. For approximate reflection, the smallest positive intertwining singular value controls the error linearly, with sharp local order. Without a uniform gap, one true matching sector and vanishing, equal measured residual norms still allow exact equality of these finite records with a separated target cross-bin. These are finite-model rigidity and instability results, not gravitational state realization or gluing.
\end{abstract}

\section{Introduction}
In a proposed quantization from intersecting null cones \cite{ch}, comparison of pure state extensions via relative boosts leads to Fourier analysis of area-transition overlaps (Sec.~7.1, Eq.~(7.1)). The Gaussian amplitude prescription in Eq.~(5.38), together with the reflected endpoint factor in Eqs.~(E.12)--(E.13), motivates a finite observation question: even with a common source pair, can two different pure extensions give the same finite measurement record but different spectral weight in a target interval?

We impose the corresponding endpoint relation at the vector level in a finite, normalized, site-pair model. The source operators act on separate tensor factors, are fixed before the two extensions are compared, and commute. This adds a restrictive compatibility requirement not captured by assigning independent signed spectral weights or choosing different sources in the two worlds. We characterize the feasible weights by a finite joint algebra, construct a minimal two-sector ambiguity, and then determine how single-sector rigidity depends on the singular gap under approximate reflection. The finite model and the physical incoming state in \cite{ch} are distinguished in Sec.~\ref{sec:scope}.

\section{The reflected finite interface}
Fix \(S,\sigma,B>0\), distinct area sites \(s_i\in(0,S)\) for \(1\leq i\leq N\), and finite complex spaces \(K_R,K_L\). Work on
\[
 \mathcal H=(\C_R^N\otimes K_R)\otimes(\C_L^N\otimes K_L).
\]
The incoming algebra is the full matrix algebra on the two site factors, tensored with identity on both hidden factors. For centre \(c\in(0,S)\), define
\[
 w_i(c)=e^{-s_i/2-(s_i-c)^2/(4\sigma^2)},\qquad
 Z(c)=\sum_i w_i(c)^2,\qquad
 \phi_c=Z(c)^{-1/2}\sum_i w_i(c)|i,i\rangle .
\]
A unit hidden vector \(\xi\in K_R\otimes K_L\) gives the pure extension \(\Omega_c=\phi_c\otimes\xi\), with the tensor factors appropriately permuted. Its restriction to the incoming algebra is the prescribed rank-one state of \(\phi_c\). Conversely every unit vector with that restriction factors in this way: the projection onto the site complement of \(\phi_c\) has zero expectation and hence annihilates it. Throughout, the same hidden vector \(\xi\) is used at every centre in a given world.

Let \(H_R=[V_{ji}]\) act on the right site and hidden factors and \(H_L=[U_{ij}]\) on the left factors. The first index of a block is the row. The matrices are Hermitian, with \(V_{ij}=V_{ji}^*\), \(U_{ji}=U_{ij}^*\), and each has operator norm at most \(B\). Their full tensor extensions commute; we denote the extensions by the same symbols. Both matrices are independent of the centre, boost and hidden vector. With the reflected sign, the output vectors \(a_R=H_R\Omega_c\), \(a_L=-H_L\Omega_c\) have components at site pair \((j,i)\)
\begin{equation}
 (a_R)_{ji}=\frac{w_i}{\sqrt Z}(V_{ji}\otimes I)\xi,
 \qquad
 (a_L)_{ji}=-\frac{w_j}{\sqrt Z}(I\otimes U_{ij})\xi .
 \label{eq:ampl}
\end{equation}
The right action starts on \((i,i)\), the left on \((j,j)\), explaining the opposite order of the indices. Our exact reflection contract is
\begin{equation}
 (V_{ji}\otimes I)\xi=(I\otimes U_{ij})\xi
 \qquad\text{for all }i,j.
 \label{eq:refl}
\end{equation}
All weights are strictly positive. Thus \eqref{eq:refl} at the vector level is equivalent to \((a_L)_{ji}=-w_j(a_R)_{ji}/w_i\) at any one centre and implies it at every centre, including both orientations and diagonal entries.

For a signed gap \(D=s_j-s_i\), let \(P_D\) project onto the site pairs of that difference, acting trivially on hidden factors. The relative boost is the unitary \(\mathcal U_\eta=\sum_D e^{i\eta D/(2\pi)}P_D\). For any set \(J\) of gaps put \(P_J=\sum_{D\in J}P_D\). With first-slot conjugate-linear inner product, define normalized observations
\begin{equation}
 \widehat R_J=\|P_Ja_R\|^2,\quad \widehat L_J=\|P_Ja_L\|^2,\quad
 \widehat C_J=-\langle a_L,P_Ja_R\rangle,\quad
 \widehat G=\langle a_L,\mathcal U_\eta a_R\rangle .
 \label{eq:observations}
\end{equation}
The directions are nonnegative with totals at most \(B^2\), and \(|\widehat C_J|^2\le\widehat R_J\widehat L_J\). Off exact reflection the cross-bin may be complex, not a probability. For convenience use unnormalized singleton weights \(R_D=Z\widehat R_{\{D\}}\), \(L_D=Z\widehat L_{\{D\}}\), \(C_D=Z\widehat C_{\{D\}}\), \(G=Z\widehat G\). Under \eqref{eq:refl}, writing \(t_{ji}=\|(V_{ji}\otimes I)\xi\|^2\), these obey
\begin{align}
 R_D(c)&=\sum_{s_j-s_i=D} w_i^2t_{ji},&
 L_D(c)&=\sum_{s_j-s_i=D} w_j^2t_{ji},\
 C_D(c)&=\sum_{s_j-s_i=D} w_iw_jt_{ji}.
 \label{eq:CD}
\end{align}
All three are then nonnegative. We prove below that \(t_{ji}=t_{ij}\), giving \(L_D=R_{-D}\), \(C_D=C_{-D}\), and
\begin{equation}
 G(c,\eta)=-C_0(c)-2\sum_{D>0}C_D(c)\cos\!\left(\frac{\eta D}{2\pi}\right).
 \label{eq:curve}
\end{equation}
Our target is \(\widehat C_J(c_0)\), or its real part off exact reflection, for \(J\subset(0,S)\). No unknown normalization is used.

\section{The matching-sector simplex}
\begin{theorem}[Complete feasible weights]\label{thm:sector}
For the fixed block families, let \(\mathcal A\) be the unital finite \(*\)-algebra generated by
\[
 V_{ji}\oplus T_{ji}\quad\text{on } K_R\oplus\overline{K_L},
 \qquad T_{ji}=U_{ij}^{\mathsf T}.
\]
The transpose is taken in fixed orthonormal coefficient bases. Decompose the restrictions of this one joint algebra into irreducible types \(\alpha\) of dimension \(d_\alpha\), with right and left multiplicities \(r_\alpha,l_\alpha\) respectively (zero is allowed). Write \(M=\{\alpha:r_\alpha l_\alpha>0\}\). A unit reflected extension exists exactly when \(M\ne\varnothing\). If it exists, the full possible array of squared transitions is precisely
\begin{equation}
 t_{ji}=\sum_{\alpha\in M}p_\alpha h_{ji}^\alpha,
 \qquad h_{ji}^\alpha=\frac{1}{d_\alpha}
 \Tr\big((V_{ji}^\alpha)^* V_{ji}^\alpha\big),
 \qquad p_\alpha\geq0,\quad\sum_\alpha p_\alpha=1 .
 \label{eq:sector_array}
\end{equation}
Here \(V_{ji}^\alpha\) is the corresponding irreducible block. Every such probability vector occurs for a pure extension, and its entries determine all the weights above. In particular one matching irreducible type fixes all these weights even if it has arbitrary multiplicity.
\end{theorem}
\begin{proof}
Reshape \(\xi\) into a coefficient matrix \(X:\overline{K_L}\to K_R\) with \(\|X\|_{\HS}=1\). Tensor contraction in the second index of \(\xi\) involves no complex conjugation of that index, so \eqref{eq:refl} reads
\begin{equation}
 V_{ji}X=XT_{ji}.
 \label{eq:intertwine}
\end{equation}
The opposite block supplies \(T_{ij}=U_{ji}^{\mathsf T}=(U_{ij}^{\mathsf T})^*\), and similarly \(V_{ij}=V_{ji}^*\). Thus \(X\) intertwines all generators and their adjoints, hence all elements of \(\mathcal A\). Separate abstract left and right algebras alone would not characterize this labelled joint intertwiner space.

The finite-dimensional unital \(*\)-algebra decomposes into full matrix blocks by minimal central projections. For matrix units \(e_{ab}\) in each block, \(e_{a1}\) is unitary between the ranges of \(e_{11}\) and \(e_{aa}\), and those ranges are mutually orthogonal and span the represented block. Thus on either side a represented block has the form \(\C^{d_\alpha}\otimes\C^{r_\alpha}\) or \(\C^{d_\alpha}\otimes\C^{l_\alpha}\), with matrix units acting on the first factor. Intertwining the joint central projections forces maps between distinct types to vanish. Intertwining the diagonal units within a common type forces equal-index entries, and off-diagonal units equate the multiplicity maps. Hence exactly all solutions are
\begin{equation}
 X=\bigoplus_{\alpha\in M} I_{d_\alpha}\otimes X_\alpha,
 \qquad \sum_{\alpha\in M}d_\alpha\|X_\alpha\|_{\HS}^2=1,
 \label{eq:Xform}
\end{equation}
where \(X_\alpha\) is an arbitrary \(r_\alpha\)-by-\(l_\alpha\) matrix subject to the indicated normalization. This also gives the converse and rules out a unit solution if there are no matching types.

Set \(p_\alpha=d_\alpha\|X_\alpha\|_{\HS}^2\). Substitution into \(\|V_{ji}X\|_{\HS}^2=\Tr(X^* V_{ji}^*V_{ji}X)\) yields \eqref{eq:sector_array}. For any prescribed simplex point choose unit multiplicity vectors \(u_\alpha,v_\alpha\) and put \(X_\alpha=\sqrt{p_\alpha/d_\alpha}\,u_\alpha v_\alpha^*\). This attains the prescribed probabilities in a single unit intertwining vector, not a classical mixture. Finally \(h_{ji}^\alpha=h_{ij}^\alpha\) by opposite-block adjoints and trace cyclicity, proving \(t_{ji}=t_{ij}\) and the symmetry asserted in \eqref{eq:curve}.
\end{proof}
In particular the sector ambiguity is a property of common representations of the \emph{joint block algebra}, not of multiplicity alone. Distinct hidden extensions within one matching sector may still exist; the result fixes their specified records, not their vector states.

\section{Exact recovery for known sources}
\begin{theorem}[Row-span criterion]\label{thm:row}
Fix the grid, source pair and \(M\ne\varnothing\). By Theorem~\ref{thm:sector}, write each supplied scalar observation as \(a_\lambda\cdot p\), with real sector row \(a_\lambda\), and the target as \(b\cdot p\). Define
\[
 \mathcal R=\operatorname{span}_{\R}\{\one,a_\lambda:\lambda\text{ supplied}\}.
\]
The target is identifiable for all reflected pure extensions if and only if \(b\in\mathcal R\). The statement also holds for a vector target coordinatewise; identifiable targets have a finite fixed-design Lipschitz recovery bound in absolute observation error.
\end{theorem}
\begin{proof}
Row membership gives a finite linear combination of observations and the known normalization \(\one\cdot p=1\). If membership fails, take a nonzero \(u\in\mathcal R^\perp\) with \(b\cdot u\ne0\). Then \(p_\pm=|M|^{-1}\one\pm\epsilon u\) are distinct interior probabilities for \(0<\epsilon<1/(|M|\|u\|_\infty)\). Theorem~\ref{thm:sector} realizes each by a pure extension. All supplied observations agree, but the target differs by \(2\epsilon b\cdot u\). This works even for infinitely many observations since the ambient row dimension is finite. For membership, taking the sum of the absolute coefficients in the finite linear combination gives a Lipschitz constant for sup-norm observation errors.
\end{proof}
A full reflected curve on any open boost interval supplies precisely the row span of its coefficients in \eqref{eq:curve}: a linear functional annihilating every evaluation gives an analytic cosine sum zero on that interval and therefore everywhere. Its even derivatives at zero form a Vandermonde system in the distinct squared frequencies (including zero), so every coefficient is zero. Thus finitely many actual evaluations already span the same rows. Normalization by \(Z(c)\) is known, rowwise positive and independent of the extension. A separate normalization by unknown directional totals need not give a linear row problem; our complete directional data also determine those totals. No uniform Lipschitz constant over designs and sources is asserted.

An immediate necessary condition for any bin ambiguity is at least two inequivalent matching types. This condition is not sufficient for arbitrary fixed sources or designs: in the two-type case a single nonconstant measured row determines the mixture. The next result shows that two types nonetheless suffice existentially, even under strong calibration observations.

\section{One scalar construction for exact and approximate aliases}
Fix \(S,\sigma,B>0\), a bin \(J\subset(0,S)\) with an open interval inside it and another outside it in \((0,S)\), and distinct predetermined centres \(c_0,\ldots,c_{m-1}\in(0,S)\), \(m\ge1\). Prescribe any finite target boost menu, append zero if absent, and denote its resulting size by \(L\ge1\).
\begin{lemma}[Disjoint positive edge patterns]\label{lem:null}
There are real symmetric scalar site matrices \(H^\pm\) supported on disjoint two-site edges of a common distinct grid in \((0,S)\), with zero diagonal and strict norm cap \(B\). Their complete signed directional weights coincide at every supplied centre. The real unnormalized edge coefficients
\[
 M_D^\pm(c)=\sum_{e=(s,s+D)}q_e^\pm w_s(c)w_{s+D}(c),\qquad D>0,
\]
where \(q_e^\pm\) are squared edge amplitudes, coincide gap by gap at every other centre, and their difference annihilates all prescribed target cosine rows. One may additionally require all target sine rows to be annihilated. In either case the normalized target positive-bin difference is \(2\lambda/Z(c_0)>0\) for some \(\lambda>0\). The site count is at most \(6m(L+1)\) in the cosine case and \(6m(2L+1)\) in the sine-and-cosine case.
\end{lemma}
\begin{proof}
Put \(K(s,u)=e^{-s-(s-u)^2/(2\sigma^2)}\). An unordered edge with endpoints \(s,s+D\), \(D>0\), and scalar Hermitian off-diagonal square \(q\) contributes \(qK(s,c)\), \(qK(s+D,c)\) to \(R_D,R_{-D}\), and \(q w_s(c)w_{s+D}(c)\) to \(C_D\). Direct square completion gives
\begin{equation}
 K(s+D,c)=e^{-D}K(s,c-D),\quad
 w_s(c)w_{s+D}(c)=\rho_D K(s,c-D/2),
 \quad\rho_D=e^{-D/2-D^2/(8\sigma^2)}.
 \label{eq:shift}
\end{equation}
Define the distinct algebraic arguments
\[
 U_D=\{c_\ell,c_\ell-D:0\le\ell<m\}
       \cup\{c_\ell-D/2:1\le\ell<m\},
 \qquad z_D=c_0-D/2.
\]
Except at the finitely many positive gaps \(D=2|c_\ell-c_0|\), \(\ell\ne0\), the target argument is not in \(U_D\). For such a nonexcluded gap put \(k=|U_D|\le3m-1\) and choose arithmetic starts \(s_j=a+jh\), \(0\le j\le k\), with \(0<kh<\min(D,S-D)\) and \(0<a<S-D-kh\). (Here \(k\ge2\) since \(D>0\) and \(c_0,c_0-D\) occur.) All \(2(k+1)\) endpoints are distinct. For later groups of edges one avoids finitely many choices of \(a\) to keep vertices disjoint.

Write
\[
 P_D(x)=\prod_{u\in U_D}(x-e^{hu/\sigma^2})=\sum_{j=0}^k b_jx^j,
 \qquad t_{D,j}=b_j e^{s_j+s_j^2/(2\sigma^2)} .
\]
The real edge-square perturbation \(t_D\) is an exact null for the kernels at \(U_D\), but not at \(z_D\), since
\[
 \sum_j t_{D,j}K(s_j,u)
 =e^{-u^2/(2\sigma^2)+au/\sigma^2}P_D(e^{hu/\sigma^2})
\]
and real exponentiation is injective. By \eqref{eq:shift}, this variation leaves all directionals and all coefficients at the other centres unchanged, and changes the target-centre coefficient at gap \(D\) by
\[
 A_D=\rho_D\sum_j t_{D,j}K(s_j,z_D)\ne0.
\]
All other positive-gap contributions of that edge group are zero.

Use the columns
\[
 v(D)=(\cos(\eta_\ell D/(2\pi)))_{\ell=1}^L
 \quad\text{or}\quad
 (\cos(\eta_\ell D/(2\pi)),\sin(\eta_\ell D/(2\pi)))_{\ell=1}^L
\]
for the two cases, of dimension \(d_v=L\) or \(2L\), respectively. Choose a nonexcluded \(D_*\) from an open interval inside \(J\). The span of these columns at nonexcluded points of an exterior open interval equals the span over all real \(D\): any annihilating real functional gives a real-analytic trigonometric sum vanishing identically. Hence one can select distinct nonexcluded exterior gaps \(D_1,\ldots,D_r\), \(r\le d_v\), with
\[
 v(D_*)=\sum_{i=1}^{r}\gamma_i v(D_i),\qquad \sum_i\gamma_i=1
\]
(the zero tag gives the last equality). Use disjoint groups with perturbations
\[
 u_{*,j}=t_{D_*,j}/A_{D_*},\qquad u_{i,j}=-\gamma_i t_{D_i,j}/A_{D_i}.
\]
They annihilate each directional row, all other-centre coefficients, and target trigonometric rows as stipulated. Their unnormalized bin change is one, since all exterior gaps are outside the bin and no other edge changes. The site count is at most \(6m(r+1)\).

To realize positive squares, put \(U=\max_e|u_e|>0\), \(\lambda=B^2/(4U)\),
\[
 q_e^\pm=B^2/2\pm\lambda u_e\in[B^2/4,3B^2/4].
\]
Let \(H^\pm\) be real symmetric with edge entries \(\sqrt{q_e^\pm}\) in both orientations and zero elsewhere, including the diagonal. Each is a direct sum of two-site blocks with norm at most \(\sqrt3 B/2<B\); nonedges give zero even if other geometric gaps coincide. Scaling the signed null by \(2\lambda\) gives the assertions.
\end{proof}

\begin{theorem}[Sharp existential two-sector ambiguity]\label{thm:alias}
Under the menu assumptions of Lemma~\ref{lem:null} there exist a common distinct positive area grid of at most \(6m(L+1)\) sites, exactly two inequivalent matching scalar types, and a common commuting pair \(H_R,H_L\) with strict norm cap \(B\). Two pure extensions of the same incoming \(\phi_c\) at every centre obey exact reflection and agree in both complete signed directional spectra at every supplied centre, the entire reflected curve at every non-target centre, and all prescribed target-centre boost readings (including zero). Their normalized reflected bin at \(c_0\) differs. The grid and pair may depend on the predetermined menu, but are fixed between worlds and across queries.
\end{theorem}
\begin{proof}
Use the cosine case of Lemma~\ref{lem:null}. Under exact reflection, \(C_D=M_D\), and \eqref{eq:curve} ensures the required boost equality.
The scalar patterns are now embedded in one fixed pair of local sources, not chosen depending on the world. Let both hidden spaces be \(\C^2\), with basis \(|+\rangle,|-\rangle\), and define
\[
 V_{ji}=\operatorname{diag}(H^+_{ji},H^-_{ji}),\qquad
 U_{ij}=V_{ji}^{\mathsf T}.
\]
On its own factors \(H_R\) is unitarily a direct sum of \(H^+,H^-\); \(H_L\) is the transpose of the full matrix in the corresponding basis. Both are Hermitian with the same strict cap, and act on disjoint tensor factors. For any \(p\in[0,1]\) and phase \(\theta\),
\[
 \xi_p=\sqrt p\,|+,+\rangle+e^{i\theta}\sqrt{1-p}\,|-,-\rangle
\]
satisfies \eqref{eq:refl} for every ordered block, and has edge squares \(p q_e^++(1-p)q_e^-\). In particular \(p=1,0\) gives the desired pure extensions. The grid, normalization and both entire local operators are common. Some scalar block entries differ between the two types since the bin differs; hence the diagonal joint algebra contains a nonconstant diagonal matrix and its spectral projections. Exactly two inequivalent scalar characters occur, each matching. With Theorem~\ref{thm:sector}, this establishes the minimum number of matching types for an existential ambiguity.
\end{proof}

\section{Approximate reflection and single-sector rigidity}
In the same coefficient representation define the linear map
\[
 \mathcal D X=(V_{ji}X-XT_{ji})_{ji},\qquad
 \varepsilon(X)=\|\mathcal D X\|_{\oplus\HS}
\]
with all ordered and diagonal blocks retained, so exact reflection is \(X\in\ker\mathcal D\). The actual endpoint-weighted vector residual at centre \(c\) has components \((a_L)_{ji}+(w_j/w_i)(a_R)_{ji}\); hence its norm satisfies
\begin{equation}
 e_c(X)^2=Z(c)^{-1}\sum_{ji} w_j(c)^2\|V_{ji}X-XT_{ji}\|_{\HS}^2 .
 \label{eq:weighted}
\end{equation}
Writing \(w_{\min},w_{\max}\) for the extreme weights at \(c\), we have \(w_{\min}\varepsilon/\sqrt Z\le e_c\le w_{\max}\varepsilon/\sqrt Z\). The inverse conversion is at most \(\sqrt{N}e^{S/2+S^2/(4\sigma^2)}\) for the stated sites and centres. This is not a dimension-free factor.

\begin{theorem}[Gap-controlled rigidity]\label{thm:rigid}
Suppose the joint algebra of Theorem~\ref{thm:sector} has exactly one matching irreducible type. If \(\mathcal D\ne0\), let \(\gamma=s_{\min}^+(\mathcal D)>0\) be its smallest strictly positive singular value. For unit \(X\), put \(r=\min(1,\varepsilon(X)/\gamma)\). There exists an exact unit reflected extension \(Y\) such that
\[
 \|X-Y\|_{\HS}\le\sqrt2\,r,\qquad
 \||X\rangle\langle X|-|Y\rangle\langle Y|\|_1\le2r .
\]
The normalized directional weights \(\widehat R_J,\widehat L_J\) of \eqref{eq:observations} differ from their fixed exact values by at most \(B^2r\); the complex \(\widehat C_J,\widehat G\) differ by at most \(2B^2r\), for any centre, gap set and boost. For two unit extensions with residuals at most \(\varepsilon\), their differences are at most \(2B^2r\) and \(4B^2r\), respectively, also subject to trivial caps \(B^2,2B^2\). In the zero-map case all extensions are already exact. The estimates also hold using \(\varepsilon=\sqrt Z e_c/w_{\min}\), or the weighted map in \eqref{eq:weighted} with its own positive singular gap.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:sector} gives a nonzero kernel and one exact record. Let \(P\) be orthogonal projection onto the kernel in HS space, \(b=\|(I-P)X\|\). The gap yields \(b\le r\). If \(PX\ne0\), choose \(Y=PX/\|PX\|\); otherwise choose any exact unit \(Y\). In both cases the overlap is \(\sqrt{1-b^2}\), and the squared vector distance \(2-2\sqrt{1-b^2}\le2b^2\). On their span the difference of rank-one projectors has eigenvalues \(\pm b\) (zero in the coincident case) and vanishes elsewhere. Thus its trace norm is \(2b\), with positive and negative trace masses each \(b\).

The isometry \(J_c:\xi\mapsto\phi_c\otimes\xi\) pulls back each directional observable to the positive operator \(J_c^*H_aP_JH_aJ_c\) between zero and \(B^2 I\). Its pairing with the projector difference is bounded by \(B^2b\). The cross-bin and boosted overlap pull back to \(J_c^*H_LP_JH_RJ_c\) and \(-J_c^*H_L\mathcal U_\eta H_RJ_c\), respectively, each of norm at most \(B^2\). Complex trace duality gives the bound \(2B^2b\). Real parts inherit it. Pairwise bounds follow by comparison with the same exact record, and the independent caps follow from the effect and operator norms. The case \(\mathcal D=0\) follows from exact rigidity. All weights in \eqref{eq:weighted} are positive, so the weighted map has the same kernel; the projection argument applies verbatim.
\end{proof}

\paragraph{Fixed positive gap: linear order is sharp.}
Take two sites \(s_1<s_2\), hidden dimensions two, real matrices \(Z_2=\mathrm{diag}(1,-1)\), \(S_2=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\), \(P_0=(I+Z_2)/2\) and \(0<a\le B/2\). Use
\[
 V_{11}=aS_2,\quad V_{12}=V_{21}=aP_0,\quad V_{22}=0,\quad T_{ji}=V_{ji}.
\]
The two local Hermitian sources have cap \(2a\le B\). The off-diagonal matrix units from \(P_0S_2\) and its adjoint generate \(M_2\) with the diagonal units. There is one matching type. In the normalized Pauli basis the commutator Gram \(\mathcal D^*\mathcal D\) has eigenvalues \(0,2a^2,6a^2,4a^2\) on \(I,S_2,Y_2,Z_2\), respectively: there is one commutator with \(aS_2\), two with \(aP_0\) and a zero block. Thus \(\gamma=\sqrt2 a\). For
\[
 X_t=(I+tZ_2)/\sqrt{2(1+t^2)},\qquad
 \varepsilon(X_t)=2a|t|/\sqrt{1+t^2},
\]
only the diagonal \(aS_2\) contributes to the residual. Because the off-diagonal \(aP_0\) commutes with \(X_t\), at \(D=s_2-s_1\) its actual cross-bin difference is
\[
 \widehat C_{\{D\}}(X_t)-\widehat C_{\{D\}}(X_0)
 =\frac{a^2w_1(c)w_2(c)}{Z(c)}\frac{t}{1+t^2}.
\]
The linear coefficient is nonzero at every legal centre. This precludes an \(o(\varepsilon/\gamma)\) modulus at these fixed sources, without asserting an optimal universal constant or a fixed-positive-gap all-observation alias.

\section{Exact finite-record instability as the gap closes}
\begin{theorem}[One true matching sector, vanishing residual]\label{thm:closing}
For every fixed menu of Lemma~\ref{lem:null} there is a common distinct grid of at most \(6m(2L+1)\) sites in \((0,S)\), hidden dimensions three, and a family of local commuting Hermitian source pairs with strict norm cap \(B\), indexed by \(0<\theta<\pi/2\). Each pair has exactly one common matching type and is fixed, identical between both worlds and independent of every queried centre or boost. Two pure extensions with hidden vectors independent of \(\theta\) and queries have unweighted residuals tending to zero, agree in both complete signed directions at every supplied centre, whole reflected curves at every non-target centre, every prescribed target boost, and even the measured weighted residual norms \(e_c\) at all supplied centres. Yet their normalized real cross-bin separation at \(c_0\) is \(d_0\cos\theta\) with \(d_0>0\) independent of \(\theta\). For sufficiently small \(\theta>0\), the singular gap is
\[
 \gamma_\theta=|1-e^{i\theta}|\min(\|H^+\|_F,\|H^-\|_F),
\]
where \(H^\pm\) are fixed nonzero scalar patterns from Lemma~\ref{lem:null}. Thus no vanishing uniform modulus in residual alone is possible, even with sources and the measured weighted residual norms supplied.
\end{theorem}
\begin{proof}
Use the sine-and-cosine case of Lemma~\ref{lem:null}; the grid and scalar patterns are independent of \(\theta\). On hidden flags \(0,+,-\), define
\begin{align*}
 V_{ji}&=\mathrm{diag}(0,H^+_{ji},H^-_{ji}),\
 T_{ji}&=\mathrm{diag}(0,e^{i\theta\,\mathrm{sgn}(s_j-s_i)}H^+_{ji},
                       e^{i\theta\,\mathrm{sgn}(s_j-s_i)}H^-_{ji}),
 \qquad U_{ij}=T_{ji}^{\mathsf T}.
\end{align*}
Opposite orientations have conjugate phases and the diagonal is zero, hence both full local matrices are Hermitian. On each flag the edge structure is unchanged, with off-diagonal modulus \(\sqrt{q_e^\pm}\); the strict norm cap survives. The tensor extensions commute. The joint diagonal labelled strings have five inequivalent types: the common zero type, two distinct real right strings and two distinct nonzero complex left strings. A nonzero left string has an imaginary component at an active upward edge while right strings are real; same-side distinctness follows from \(H^+\ne H^-\). The joint algebra separates distinct strings by coordinate spectral projections, whose products isolate each. Thus only zero matches and the intertwining kernel is one-dimensional.

Use \(X_\pm=E_{\pm\pm}\), the hidden unit product flags with the same pure site restriction. With \(r_\theta=|1-e^{i\theta}|\),
\[
 \varepsilon(X_\pm)=r_\theta\|H^\pm\|_F .
\]
The phases preserve directional norms, which equal those in the scalar construction. At a positive gap the actual cross-bin first-slot conjugation gives
\[
 C_D^\pm=e^{-i\theta}M_D^\pm,qquad
 C_{-D}^\pm=e^{i\theta}M_D^\pm,\qquad
 G^\pm(c,\eta)=-2\sum_{D>0} M_D^\pm(c)\cos(\eta D/(2\pi)-\theta).
\]
These are unnormalized quantities and no positivity of complex cross weights is assumed. At other centres \(M_D\) agree gap by gap; at target boosts both sine and cosine rows cancel, so the entire stipulated record agrees exactly. The normalized complex target difference is
\(\widehat C_J^+(c_0)-\widehat C_J^-(c_0)=2\lambda e^{-i\theta}/Z(c_0)\).
Its real separation is \(d_0\cos\theta\), with \(d_0=2\lambda/Z(c_0)>0\). Moreover \eqref{eq:weighted} gives
\[
 e_c(X_\pm)^2= r_\theta^2 Z(c)^{-1}
 \sum_{ji}w_j^2|H^\pm_{ji}|^2=r_\theta^2\sum_D\widehat L_{\{D\}}(c;X_\pm).
\]
The measured weighted norms are equal between worlds at every supplied centre and at most \(r_\theta B\). Any deterministic target estimate using the stipulated common inputs has error at least \(d_0\cos\theta/2\) in one of the worlds. There is only a common small upper bound, not an equality assertion, for the unweighted residuals.

Finally on the matrix-unit basis \(E_{ab}\) of hidden maps the defect Gram is diagonal, with squared singular values \(\sum_{ji}|v_{ji}^a-t_{ji}^b(\theta)|^2\), for the labelled scalar block strings. Only \(a=b=0\) is exactly zero. For \(a=b=+,-\), the singular values are \(r_\theta\|H^\pm\|_F\). All other pairs have strictly positive limits as \(\theta\to0\) by pairwise inequality of the zero, plus and minus real strings. Finiteness gives the asserted gap for all sufficiently small positive phases. The gap closes at the same order as the two residuals. This is consistent with Theorem~\ref{thm:rigid}.
\end{proof}
The family changes the left phases between experiments, never the operators between the two worlds of one experiment. For a fixed finite pair with positive gap, error still vanishes as residual tends to zero. Equality of measured weighted norms does not imply equality of full residual vectors or of exact unweighted norms.

\section{Scope and relation to gravitational matching}\label{sec:scope}
The endpoint factor \(w_j/w_i=e^{-(s_j-s_i)/2}\sqrt{f_c(s_j)/f_c(s_i)}\), where \(f_c(s)=e^{-(s-c)^2/(2\sigma^2)}\), and the minus sign retain the amplitude convention of \cite{ch}, Eqs.~(5.38) and (E.12)--(E.13). Here the blockwise vector equality is an explicit additional model assumption. The full incoming site-pair algebra has a pure Gaussian-superposed area restriction at each centre, common between worlds but different between centres. Its site area projections are not central in that algebra. This is not the fixed physical area incoming state and full source algebra of Sec.~7.1 of \cite{ch}; we do not derive the local block operators from the reduced-action matching (Eq.~(4.27)), clock restriction (Eq.~(5.36)), or successive-source gluing. We also keep the width independent of the centre, unlike the later centre-dependent variance choice in Eq.~(5.86).

Exact reflection and fixed commuting sources alone do not preclude finite-record spectral ambiguity. Matching irreducible types characterize exact spectral rigidity, and the positive singular gap controls its quantitative extension. Our approximate relation is a finite test of this rigidity; no physical source phase deformation or gap closure is derived. A physical application would need to establish which joint block algebra and reflected extensions the actual constrained source construction admits. Even if only one matching type survives, the present theorem addresses spectral records, not full state uniqueness. Nor do we claim an alias for every preassigned grid, for adaptive observations, or for a complete target-centre curve, which already determines all its finite-gap coefficients. The constructions supply no uniform separation or noise rate as the menu grows, nor an alias under additional full residual-vector measurements.

\smallskip\noindent\textbf{Use of AI.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\smallskip\noindent\textbf{Reproducibility.} The original predecessor and independently audited research records, exact diagnostics and replay outputs are retained in the author's research archive. The public manuscript gives the mathematical proofs and does not require access to that archive. These finite checks verify selected intertwiner and Gaussian-null constructions; the general results rest on the proofs above.

\end{document}